\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Cycle products and factor complexity of affine walks},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 11D61, 68R15, 11J87, 37B10},
  pdfkeywords={factor complexity, affine walks, Subspace Theorem, parity words}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{kappa}{1.7095}{%
  \ifstrequal{#1}{parity}{1100}{%
  \ifstrequal{#1}{state0}{5}{%
  \ifstrequal{#1}{state1}{13}{%
  \ifstrequal{#1}{state2}{20}{%
  \ifstrequal{#1}{state3}{10}{%
  \ifstrequal{#1}{state4}{5}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{parity}{one thousand one hundred}{%
  \ifstrequal{#1}{state0}{five}{%
  \ifstrequal{#1}{state1}{thirteen}{%
  \ifstrequal{#1}{state2}{twenty}{%
  \ifstrequal{#1}{state3}{ten}{%
  \ifstrequal{#1}{state4}{five}{%
  \textbf{[MISSING WORD: #1]}}}}}}}%
}

\title[Cycle products and factor complexity of affine walks]{Cycle products and factor complexity of affine walks}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 29, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $5$ of $5$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, and \url{https://mathdiscoveries.org/results/cycle-products-factor-complexity-affine-walks}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
When must a long affine walk have many distinct edge blocks? On a finite directed multigraph with positive rational slopes, we give a criterion for every choice of rational translations. We ask when, for all fixed $A>0$, $B\ge1$ and $0<\eta\le1$, some integer $K\ge2$ forces more than $An$ length-$n$ factors on every length-$Kn$ walk for all large $n$, provided rational states have magnitude at least $2^{\eta n}$ and both reduced denominators and initial magnitude are at most $2^{Bn}$. This uniform property holds for all translations exactly when no strongly connected component contains a nonempty multiset of simple cycles with integer slope product. Failure gives integer counterexamples with zero translations. The forward direction uses the $S$-unit equation theorem and the Subspace Theorem of Schlickewei. For the last-digit map in bases congruent to two modulo four, every positive integer orbit without repeated states has parity complexity $P(n)/n\to\infty$. Companion page and archive: \url{https://mathdiscoveries.org/results/cycle-products-factor-complexity-affine-walks}.
\end{abstract}

\maketitle

\section{What can a long repetitive walk carry?}
Put two loops of slopes $3/2$ and $2/3$ at different vertices. Can walks with few distinct blocks carry large rational states for a long time on a limited initial and denominator budget? A return route between the vertices changes the answer, even if travel costs a denominator.

Let $G$ be a finite directed multigraph, with loops and parallel edges allowed. Each edge $e$ carries $x\mapsto a_ex+b_e$ with $a_e\in\mathbb Q_{>0}$ and $b_e\in\mathbb Q$. A walk $W=e_0\cdots e_{T-1}$ follows incident edges in their direction. Write $a(W)=\prod_{i<T}a_{e_i}$, with empty product one. States are rationals satisfying $x_{i+1}=a_{e_i}x_i+b_{e_i}$ for $0\le i<T$. Write $\operatorname{den}$ for the positive reduced denominator and $p_W(n)$ for the number of distinct contiguous length-$n$ edge words in $W$. Parallel edges retain their identities.

A simple cycle is a nonempty closed walk with distinct vertices before its final return. Identify cyclic rotations. Components below are the classes of mutual reachability. Consider two conditions on the slopes.

\textbf{(I)} In each component, no nonempty finite multiset of simple cycles has integer product of slopes, counting multiplicities.

\textbf{(II)} For every choice of rational translations and all real $A>0$, $B\ge1$, $0<\eta\le1$, there exist integers $K\ge2$, $n_0\ge1$ such that for every integer $n\ge n_0$, every length-$Kn$ walk carrying states with
\[
 |x_0|\le 2^{Bn},\quad |x_i|\ge 2^{\eta n},\quad
 \operatorname{den}(x_i)\le 2^{Bn}
\]
for $0\le i\le Kn$ satisfies $p_W(n)>An$. Only the start has an upper size bound.

\begin{theorem}[Cycle criterion]\label{thm:criterion}
Conditions (I) and (II) are equivalent. The counterexamples on failure can always be taken as in Proposition~\ref{prop:tour}.
\end{theorem}

\begin{proposition}[Growth]\label{prop:growth}
For every graph as above, (I) implies (II).
\end{proposition}

\begin{proposition}[Integer counterexamples]\label{prop:tour}
If (I) fails, there are fixed reals $A,B\ge1$ such that for every pair of integers $2\le K\le n$ there is a length-$Kn$ walk with zero translations, positive integer states, $x_0\le 2^{Bn}$, every $x_i\ge 2^n$ and $p_W(n)\le An$. Thus (II) fails already for those translations and constants with $\eta=1$.
\end{proposition}

The forward direction uses finiteness for $S$-unit equations and Schlickewei's Subspace Theorem. The converse is elementary. The test is finite, although the proof gives no effective forward thresholds.

For even $b\ge2$, define $T_b(x)$ on positive integers as $x/2$ for even $x$ and $((x\bmod b)x+1)/2$ for odd $x$, using least nonnegative residues. For $x_{t+1}=T_b(x_t)$ write $P(n)$ for the number of different length-$n$ blocks in $(x_t\bmod 2)_{t\ge0}$.
\begin{theorem}[Last digits]\label{thm:digits}
For every integer $b\equiv2\pmod4$, $b\ge2$, and positive integer start, either $x_t=x_{t'}$ for some $0\le t<t'$ or $P(n)/n\to\infty$.
\end{theorem}
\begin{corollary}[Decimal case]\label{cor:decimal}
Every positive integer orbit in base ten either repeats a state or satisfies $P(n)/n\to\infty$, including any orbit switching infinitely often between residues zero and one modulo five.
\end{corollary}

\subsection{Precedents and the extra difficulty}
L.~Weaver's finite descent theorem and corollary (rStation, Collatz paper 173, v1, \url{https://rstation.ai/problems/collatz/papers/173}) give the shortcut Collatz case at $n=\lfloor\log_2|x|\rfloor$. For signed rational starts of sufficiently large magnitude and odd denominator at most $|x|^d$, $d\ge0$, staying at magnitude at least $|x|^\eta$ for $Kn$ steps forces more than $An$ factors, for fixed $A>0$ and $0<\eta\le1$. The corollary already gives the full limit for aperiodic rational shortcut trajectories with odd denominator. For the same signed shortcut map with the same odd denominator bound and $0<\eta\le1$, rStation Paper 235 (\url{https://rstation.ai/problems/collatz/papers/235}, Theorem 4.2(2)) gives explicit horizons at a different factor length. Put $c=\log_2(3/2)$. For $0<A<1/c$ and $C>(d+1)/(1-Ac)$ take $W=\lceil Cn\rceil$ with $n=\lfloor\log_2|x|\rfloor$. For sufficiently large $|x|$, at most $AW$ distinct length-$W$ factors in the first $Kn$ letters force a drop below $|x|^\eta$ by step $Kn$, with $K=\lceil(1+A)(C+1)+1\rceil$. Here $d$ denotes the exponent called $b$ there. Papers 236, 240 and 243 there study related excursions, cores and substitution schedules.

Espinoza \cite{esp} studies the structure of low complexity subshifts. Our finite word need not come from a minimal subshift. We follow Weaver in marking branching and terminal factors, clearing moving denominators together and using two applications of the Subspace Theorem. With that theorem Adamczewski, Bugeaud and Luca \cite[Th\'eor\`eme~1]{abl} proved a combinatorial transcendence criterion, and with an extension of it Adamczewski and Bugeaud \cite[Theorem~1]{ab} proved superlinear complexity for the digits of irrational algebraic numbers in integer bases. Here the length scale can vary independently within the bounds, transitions are unrestricted except for incidence, and no single prime need grow on all walks. A weighted valuation picks a prime only after a leading term has been fixed. The converse must also pay for travel between disjoint cycles.

For comparison, Stephan proves the full limit for the steering word of rounded powers of $3/2$ \cite{steer}, with a stronger subsequence estimate in \cite[Theorem 1.3]{quarter}. For the later paper \cite{half} we read only the abstract. It reports that the ratio of steering complexity to $n(\log n)^\alpha$ has infinite limsup for every $\alpha<1/2$. The full limit for the steering word is also a case of Theorem~\ref{thm:criterion}. The nearest integers $m_j$ to $(3/2)^j$ satisfy $2m_{j+1}-3m_j\in\{-2,-1,0,1,2\}$ by rounding. These are five edge labels on one vertex with slope $3/2$ and translations half the labels. Starting at $j=n$ gives the required bounds with $B=2$, $\eta=1/2$ for large $n$. For the minimal word, which comes from $z\mapsto\lceil3z/2\rceil$, Stephan's Theorem 5.9 \cite{minimal} assumes rationality of the growth constant and gives an unbounded ratio along a subsequence. S.~Chen \cite[Corollary~3.3]{chen} proves the full limit for the error word of $z\mapsto\lceil(pz+r)/q\rceil$ with coprime $p>q>1$, integer $r$ and any integer start for which that word is not constant. The quantitative form~(1) of Theorem~1 in \cite{chen} implies more of Proposition~\ref{prop:growth}, rational states included. It suffices that in each strongly connected component either every simple cycle has slope below one, so that long walks there cannot keep large states, or all simple cycle slopes are positive integer powers of one non-integer rational above one. In the second case, rescaling the vertices over a number field turns a walk into a single series in one base. This covers every graph satisfying (I) whose edges all have the same slope. The route does not reach components with multiplicatively independent cycle slopes that are not all below one, the converse, or Theorem~\ref{thm:digits} for $b\ge6$.

Among other parity results, Yates \cite{yates} gives a bound on prefixes of length $Kn$ for algebraic irrational $2$-adic inputs, which excludes the rational states here. J.~Chen \cite{blocks} studies independence of families of steering blocks with restrictions on their positions. For these two works we read only the abstracts.

Several works prove weaker or conditional forms of the forward direction for the $3x+1$ graph, one vertex with loops $x\mapsto x/2$ and $x\mapsto(3x+1)/2$. For rational starts Weaver's corollary covers them all. Let $p(L)$ be the number of length-$L$ factors of a parity word that is not eventually periodic, and put $\kappa=1/\log_2(3/2)=\val{kappa}\ldots$. Dubickas \cite[Theorem~5]{dub} proves $p(L)>\val{kappa}L$ for all large $L$ on positive integer orbits tending to infinity. De Jesus \cite[Corollaries~9.3 and~9.4]{sturm} carries this over to rational starts as $\liminf p(L)/L\ge\kappa$, crediting the step to a note of Pham, and so excludes Sturmian parity words. Two further papers of De Jesus, \cite[Theorem~17.2 and Corollary~17.3]{rote} and \cite[Theorem~9, Corollaries~11 and~12]{drift}, use the drift $k_t\log_23-t$, where $k_t$ counts the ones among the first $t$ letters. For rational starts they again give $\kappa$, and $p(L)/L\to\infty$ when the largest rise of the drift within the first $N$ letters is $o(N)$. Allikvere \cite{shadow} proves $p(L)/L\to\infty$ for rational starts when the ones have density exactly $\log2/\log3$ (Corollary~4.5), and for algebraic starts when their uniform upper density is at most $\log2/\log3$ (Corollary~5.11). For algebraic starts that paper also gives $\liminf p(L)/L\ge\kappa$ without a density condition (Corollary~5.7) and excludes Sturmian parity words. Bondurant-David \cite[Theorem~1.1]{arcs}, using a bound of Allikvere, proves that no rational start has a parity word coding an irrational rotation by an arc. Such words have $p(L)\le2L$.

For ceiling iteration $x\mapsto\lceil px/q\rceil$ with coprime $p>q>1$ and positive integer start, Dubickas \cite[Theorem~3]{dub} proves that the errors $qx_{j+1}-px_j$ have complexity with $\liminf P(L)/L\ge\log q/\log(p/q)$. The corollary of S.~Chen above gives the full limit there. We claim none of the cases credited in this section as new.

The last-digit maps come from earlier work. The map $T_b$ appears for even bases in \cite{ouro}, whose Lemma~14 codes residues modulo $5\cdot2^k$ in base ten by the residue modulo five and $k$ parities. Section~6.1 there extends this to $b=2m$ with $m$ odd, using the residue $r$ modulo $m$ with the transitions $r\mapsto r/2$ at an even state and $r\mapsto(r^2+1)/2$ at an odd one. Section~\ref{sec:parity} takes its graph and coding from there. That paper and \cite{ourodens,ourocol} concern descent, density and cycles, and we found no count of parity blocks along an orbit in them. In base four, $x=2y+1$ turns the map on odd states into the shortcut Collatz map \cite{ouro}. There the digits $1$ and $3$ record the parity of $y$. An even start reaches an odd state after finitely many halvings, and removing that initial part cannot raise the number of factors. The digit statement of Section~\ref{sec:parity} in that base is therefore a case of Weaver's corollary.

\section{Separating the cycles}
Write $M(W)=1/a(W)$. Fix the finite set $S_f$ of primes in slopes and nonzero translations, adjoining $2$ if needed. Set $d(W)=(v_p(M(W)))_{p\in S_f}$, where $v_p(p)=1$. In a component take the convex hull of the vectors of simple cycles together with the coordinate unit vectors. It contains zero precisely when (I) fails there. Indeed a convex representation of zero with minimal support has affinely independent support, since a dependence allows a perturbation to eliminate a term. Its coefficients are therefore rational. Clear denominators to obtain a nonempty cycle combination with sum coordinatewise nonpositive. Conversely such a combination can be completed to zero by unit vectors and normalized.

Otherwise the point $\lambda$ of least Euclidean norm in the hull has $\lambda\cdot d\ge\|\lambda\|^2>0$ for every generator $d$, by differentiation along the segment to $d$. In particular all weights are positive. This gives a finite test by rational linear feasibility. For the one-way example, give the connecting edge slope one. Taking each loop $n$ times gives slope one for the whole journey, yet the two singleton components separately satisfy (I). The reciprocal vectors require opposite strict inequalities between the weights at two and three. No common choice is possible. Subsequence extraction supplies no $K$ or $n_0$. Erasing a shortest interval between equal vertices repeatedly removes simple cycles and leaves a path of length less than the vertex count. Each removal costs at most that count in length. Hence for constants $c>0,C\ge0$ throughout the component,
\[
 \lambda\cdot d(W)\ge c|W|-C.
\]
For nonempty closed walks the remainder is empty and the scalar product is strictly positive, so $M(W)\ne1$. For example slopes $15/4,\frac{2\cdot5}{3}$ on two loops have inverse vectors $(2,-1,-1),(-1,1,-1)$ at $2,3,5$. Weights $(4,6,1)$ give one on each, while no coordinate alone works.

\subsection{The tour when separation fails}
Choose the offending cycles $C_i$ with positive multiplicities $m_i$ and product $q=\prod_i a(C_i)^{m_i}\in\mathbb Z_{\ge1}$. Connect successive basepoints cyclically by fixed paths. Traverse each $C_i$ exactly $nm_i$ times before taking its connector. The tour has length $L=\sigma n+\pi$ with $\sigma=\sum_i m_i|C_i|\ge1$ and total connector length $\pi$. Its slope is $q^nh$, where $h$ is the connector product. Repeat and truncate to $Kn$ letters. There are at most $L\le(\sigma+\pi)n$ factors by starting position modulo $L$.

Choose a positive integer $D$ clearing all slope denominators, put $u=\min(1,\min_e a_e)$ and $v=\min(1,h)$. Every prefix slope is $(q^nh)^r s$ with $r\le K\le n$, $D^Ls$ integral and $s\ge u^L$. Start at
\[
 x_0=\operatorname{den}(h)^n D^L
 \left\lceil 2^n v^{-n}u^{-L}\right\rceil.
\]
With zero translations all prefix states are integers at least $2^n$, and $\log_2 x_0\le Bn$ for a fixed $B\ge1$ because $L\le(\sigma+\pi)n$. Take $n\ge\max(K,n_0)$ to contradict any proposed thresholds. In the opening example connectors of slopes $1/5,1/7$ prevent any closed walk using both loops from having integer slope. The multiset still has product one.

\section{Extracting a short list of coordinates}
Assume (I) and suppose (II) fails at fixed parameters and translations. Take $K=n_0=i\to\infty$ to obtain counterexamples with $n\ge i$. A walk leaves each component at most once. Pass to a subsequence with fixed component itinerary and each internal length divided by $n$ converging in $[0,\infty]$. The first infinite limit starts after $O(n)$ edges. Retain this internal word $w$ of length $T$, renumbering states. Then $T/n\to\infty$ and the lower, denominator and factor bounds persist. The new start satisfies $|x_0|\le2^{O(n)}$ since $1+|x|$ increases by at most a fixed factor per step.

\subsection{Branches and short returns}
At order $k$, nodes are length-$k$ factors, transitions length-$(k+1)$ factors joining prefix to suffix. Mark the terminal node and all nodes of outdegree at least two. Only the terminal node can be a sink. Thus the sum of positive outdegree excesses above one is at most $p_w(k+1)-p_w(k)+1$. Summing from $\lceil n/2\rceil$ to $n-1$ gives a $k$ there with excess at most $3A+1$. The numbers of marks and transitions leaving marks are bounded. Also $p_w(k)\le p_w(n)+n-k=O(k)$ by extending to the right except at the end.

An arc runs from one marked position to the next, spelling the letters from the first up to but excluding the second. Its first transition determines the entire arc and end mark. An unmarked node cannot repeat before a mark, since deterministic continuation would cycle forever and miss the terminal mark. An interval of unmarked positions from $a$ to $b$ therefore has length $b-a\le p_w(k)-1$, since its nodes are distinct and differ from the terminal one. Thus the initial wait and every arc have length $O(k)$. Pass to a subsequence fixing the number $\beta$ of marks and number of arc types and making each type's length divided by $k$ converge. Long types have length at least $\theta k$ for some fixed $\theta>0$, short types have length at most $\ell=o(k)$, taking $\ell\ge1$.

In a run of short arcs, either all successive marks are distinct or a first repetition occurs by arc $\beta$. In the second case let $t$ be the earlier position of that pair and $\pi\le\beta\ell$ its displacement. For large $k$ the word is periodic of period $\pi$ from $t$ through the last mark and at least $k-2\beta\ell$ letters beyond it. Indeed equal nodes give periodicity from the first occurrence through the second plus $k$ letters. In each sliding window of $\beta+1$ marks take a repeated pair, starting with the specified pair. Successive intervals overlap by at least $k-2\beta\ell$, eventually greater than the sum of the periods. For a shorter run the first interval alone suffices. On an overlap of length at least $p+q$, a $p$-periodic pattern with period $q$ there has its full residue table modulo $p$ invariant under addition of $q$. Thus it has period $\gcd(p,q)$, and likewise for the other pattern. They agree throughout the union with this common period. Induction proves the assertion.

\subsection{Why a short return cannot last forever}
Let the inverse affine map of a block $U$ be $I_U(z)=M(U)z+g(U)$, so $I_{UV}=I_U\circ I_V$. Here $U$ is traversed first, so undoing $V$ comes first. For a reduced rational $a/d$ put $H(a/d)=\max(|a|,d)$. The logarithmic heights of $M(U),g(U)$ are $O(|U|+1)$ by multiplying affine matrices after clearing a fixed common denominator. The fixed point $Q(Z)=g(Z)/(1-M(Z))$ of a nonempty closed block has the same bound, by the elementary height inequalities for products and sums.

Let $V$ run from $t$ to the last mark of the short run and put $L=|V|$. Since $k-2\beta\ell>2\pi$ eventually, periodicity repeats the initial edge after one period at each end of $V$. Thus the length-$\pi$ blocks $Z,Z'$ there are closed rotations. The identity $ZV=VZ'$ sends the fixed point of $I_{Z'}$ under $I_V$ to that of $I_Z$. Consequently
\[
 x_t-Q(Z)=M(V)(x_{t+L}-Q(Z')).
\]
Both anchors have height $2^{o(k)}$, whereas the states have magnitude at least $2^{\eta k}$. Neither difference vanishes. If $t=O(k)$, the left difference has height $2^{O(k)}$, and the right parenthesis has denominator $2^{O(k)}$ regardless of its size. Taking valuations bounds each $v_p(M(V))$ above by $O(k)$. Weighted growth now gives $L=O(k)$.

Thus the first long arc begins at $t_0=O(k)$, and for every fixed $j$ the $j$th long arc exists eventually and starts at $t_j=O_j(k)$. Indeed the wait, a long arc and the subsequent short run each preserve this bound inductively. Ending at the terminal mark after boundedly many long arcs would contradict $T/k\to\infty$. Also $t_j\ge j\theta k$.

\subsection{Grouping the inverse branches}
Each interval $[t_j,t_{j+1})$ consists of a long arc and a short run. Split it as $UV$ with $V$ as above, using empty $V$ and zero anchors if there was no repeat. Put $R=g(U)+M(U)Q(Z)$ and $Q'=Q(Z')$. The triples $(R,Q(Z),Q')$ range over a bounded list at each scale. Indeed the long arc and at most $\beta$ following short arcs through the first repeat determine $U,Z$, while the final mark supplies $Z'$ as its prefix. Without a repeat the whole list of arcs is bounded in length.

Write $m(s)=M(w[0,s))$, $M_j=m(t_j)$ and $g_*=g(w[0,t_0))$. Multiply by the positive integer $\delta$ formed from $\operatorname{den}(x_0)$ and the product of both anchor denominators for each triple in the list. Then $\delta\le2^{O(k)}$. Put $Y_0=\delta(x_0-g_*)$ and list $\delta R,\delta Q'$ as $Y_1,\ldots,Y_m$, padding with zeros to fixed length. All are $S$-integers, where $S=S_f\cup\{\infty\}$, since inverse coefficients have denominators supported there. Their heights are at most $2^{C_0k}$ for fixed $C_0$, since $|U|=O(k)$ uniformly. The $M_j$ are positive $S$-units of height $2^{O_j(k)}$. The inverse identities telescope for each fixed $N$ to
\begin{equation}\label{eq:tel}
 Y_0+\sum_{j<N}(M_{j+1}Y_{\psi_j}-M_jY_{\phi_j})
 = M_N\xi_N ,
\end{equation}
where $\phi_j,\psi_j$ index $\delta R,\delta Q'$ for the $j$th triple and $\xi_N=\delta x_{t_N}$. In particular $v_p(\xi_N)\ge-2Bk$ for every prime, uniformly in $N$.

For $s=O_j(k)$ the recurrence gives
\[
 m(s)=\frac{x_0}{x_s}\prod_{h<s}
 \left(1+\frac{b_{e_h}}{a_{e_h}x_h}\right).
\]
The absolute product is at most $\exp(O_j(k)2^{-\eta n})$, so $m(s)\le2|x_0|2^{-\eta n}$ eventually. For a block starting at $s$, its inverse constant times $m(s)$ is the sum over its positions $h$ of $-m(h)b_{e_h}/a_{e_h}$. Hence $|Y_0|\ge\delta|x_0|/2$ eventually. Each of the two terms per index in \eqref{eq:tel} has magnitude at most $|Y_0|2^{-\eta k+o(k)}$ for fixed $j$, using also the subexponential anchor heights. This strict gap will keep one coefficient independent of the cutoff.

\section{Excluding the telescoping identity}
We use two external results. First, a rational linear equation $\sum a_i u_i=1$ with nonzero coefficients has finitely many solutions in rational $S$-units without a vanishing nonempty subsum \cite[Theorem 1.1]{ess}. The group of tuples has finite rank because only finitely many primes occur. Second, use Schlickewei's theorem \cite[Theorem 2.3]{bilu} with rational forms. We spell out the consequence used twice below.

For $d\ge2$ take $d$ fixed independent rational linear forms at each place of $S$, with $|p|_p=p^{-1}$. Suppose nonzero vectors of $S$-integers have coordinate heights at most $2^{Ck}$ and the product of all absolute values of the forms at their respective places is at most $2^{-\epsilon k}$ for fixed $C,\epsilon>0$. They lie in finitely many proper rational subspaces for large $k$. Indeed multiply by the product of their reduced denominators, an $S$-unit, leaving the product unchanged by the product formula. The resulting integer vector has maximum norm at most $2^{(d+1)Ck}$. Apply the theorem with exponent $\epsilon/(2(d+1)C)$. A proper linear relation over an extension on rational points yields a rational one by taking a nonzero coefficient component in a rational basis.

\subsection{A field of sequences}
Work modulo eventual equality along a subsequence of scales. By diagonal extraction stabilize every fixed pair of indices in \eqref{eq:tel}, the zero status of each $Y_a$, and the truth of every equality between a Laurent monomial in the $M_j$ and a positive rational $S$-unit. These tests are countable. At the same time take limits
\[
 w_{j,p}=\lim v_p(M_j)/k,\quad
 \alpha_a=\lim k^{-1}\log_2|Y_a|
\]
for each prime in $S_f$ and each eventually nonzero coordinate, using the height bounds. For any fixed monomial $\mu$ its real rate $\rho(\mu)=\lim k^{-1}\log_2|\mu|$ exists by prime factorization. Its height is $2^{O_\mu(k)}$. Allow positive constant $S$-unit factors and identify monomials up to such constants. The resulting multiplicative group $\Gamma$ is torsion free by positivity.

Monomials of distinct classes admit no nontrivial rational linear relation even on an infinite subsequence. Otherwise choose a minimal subsum vanishing infinitely often and discard occurrences of shorter vanishing subsums. Dividing by the negative of one term produces a nondegenerate unit equation. Finiteness forces some ratio to repeat infinitely often, hence to be constant eventually by extraction. Thus their rational span is a ring $R$ with unique support in $\Gamma$. Every nonzero element is eventually nonzero and its fraction field $F$ embeds in sequences modulo eventual equality on every further infinite subsequence.

The rate of a nonzero sum in $R$ is the maximum of the rates in its support. The upper bound is immediate. Any strict loss along a subsequence makes the absolute sum at most $2^{-\epsilon k}$ times one maximal monomial for some $\epsilon>0$. For two or more terms, take the vector of monomials and all coordinate forms, replacing just that maximal coordinate at infinity by the sum with its rational coefficients. The replacement coefficient is nonzero, ensuring independence. The product was one and becomes at most $2^{-\epsilon k}$. The subspace consequence forces a rational relation infinitely often, a contradiction. A single term gives equality directly. Rates therefore extend additively to $F^\times$, by subtraction on quotients.

\subsection{A fixed leading term}
Pass to an infinite subset minimizing the dimension $r$ of the span of all $Y_a$ over $F$. It is positive since $Y_0$ survives. Restriction to any infinite subset is surjective on the spans and now injective by minimality. Choose a basis $Z_b=Y_{i_b}$, $1\le b\le r$, maximizing
$\rho(\det Z)-\sum_b\alpha_{i_b}$
among such bases, with determinants in a fixed reference basis. Write $Y_a=\sum_b c_{ab}Z_b$. Replacing column $b$ by $Y_a$ multiplies the determinant by $c_{ab}$, so whenever this coefficient is nonzero,
\[
 \rho(c_{ab})+\alpha_{i_b}\le\alpha_a .
\]
Take a common nonzero $D\in R$ making $d_{ab}=Dc_{ab}\in R$. Every support class of $d_{ab}$ has rate at most $\rho(D)+\alpha_a-\alpha_{i_b}$.

Multiplying \eqref{eq:tel} by $D$ gives $\sum_b J_b Z_b=DM_N\xi_N$, with
\[
 J_b=d_{0b}+\sum_{j<N}
 (M_{j+1}d_{\psi_j b}-M_jd_{\phi_j b}).
\]
Some $b_*$ satisfies $\rho(d_{0b_*})+\alpha_{i_{b_*}}\ge\rho(D)+\alpha_0$ by the triangle inequality applied to $DY_0$. Order $\Gamma$ first by rate and then lexicographically in a basis of its rational tensor space, into which it embeds by torsion freeness. This order respects multiplication. Choose a representative $\mu_*$ of the greatest class in $d_{0b_*}$. Every correction in that column has support of rate at most
$\rho(D)+\alpha_0-\eta-\alpha_{i_{b_*}}$
by the gap and the coefficient bound. Thus the same greatest class survives for every $N$.

\subsection{Choosing a prime and amplifying the gain}
The heights of $D,Z_{b_*},\mu_*$ are $2^{O(k)}$ by the finite expressions defining them. Fix $C_1$ such that eventually $v_p(D/(Z_{b_*}\mu_*))\ge-C_1k$ for all primes $p$. This is possible since $p^{|v_p(z)|}\le H(z)$ for every prime $p$ and nonzero rational $z$, whence $|v_p(z)|\le\log_2 H(z)$. Weighted growth and $t_N\ge N\theta k$ give $\sum_p\lambda_p w_{N,p}\ge cN\theta$. Only now fix $N$ and a prime $p$ with
\[
 w_{N,p}>C_1+2B+2(C_0r+1).
\]

The subgroup generated by $[M_N]$ and the supports of all $J_b$ is free abelian of finite positive rank $d$, since $w_{N,p}>0$. Choose monomial representatives $\gamma_1,\ldots,\gamma_d$ of a basis. Write $J_b=\sum_e q_{be}\gamma^e$ with finitely supported rational coefficients. The leading exponent $e_*$ in column $b_*$ gives $\gamma^{e_*}=u\mu_*$ for a constant unit $u$.

Take a large integer box $\mathcal B=[-L,L]^d\cap\mathbb Z^d$. At least half its points $s$ allow every support translate $s+e$ to stay in the box, since deleting a fixed boundary width suffices. For coordinates $X_{be}$ indexed by $b$ and $e\in\mathcal B$, evaluate at $Z_b\gamma^e$. Use all coordinate forms except at $p$, where for each such $s$ replace $X_{b_*,s+e_*}$ by
\[
 L_s=\sum_{b,e}q_{be}X_{b,s+e}.
\]
These forms are independent. In the replaced columns the entry at shift $s'$ in row $s$ is $q_{b_*,e_*+s'-s}$. The diagonal is nonzero and any off-diagonal entry requires $[\gamma^{s'}]<[\gamma^s]$, giving a triangular matrix.

Initially the product of absolute values is at most $2^{C_0kr|\mathcal B|}$ since the monomials are units and $\prod_{v\in S}|Z_b|_v\le H(Z_b)$. Each replacement evaluates to $\gamma^s DM_N\xi_N$. Dividing by the removed coordinate leaves valuation at least
\[
 v_p(M_N)-(C_1+2B)k-v_p(u),
\]
eventually greater than $2(C_0r+1)k$. As $p\ge2$, the resulting product is at most $2^{-k|\mathcal B|}$. The box is now fixed, so all coordinate heights are $2^{O(k)}$ and the dimension is at least two. The second subspace application yields a nonzero rational relation among $Z_b\gamma^e$ infinitely often. Group by $b$. Stable independence over $F$ makes each coefficient zero, and distinct monomial classes force all rational coefficients to vanish. This proves the forward implication of Theorem~\ref{thm:criterion}.

\section{Recovering edge words from parity}\label{sec:parity}
Suppose a positive integer orbit has no repeated state. It eventually stays above each fixed bound, since there are only finitely many smaller states. For large $n$ take the first index $y$ after which all states, including $x_y$, are at least $2^n$. Then $y>0$ and $x_{y-1}<2^n$. For odd $x$, the numerator is at most $(b-1)x+1\le bx$ since $x\ge1$. Since $T_b(x)\le(b/2)x$, we have $x_y\le2^{Bn}$ with $B=1+\log_2(b/2)$. Denominators equal one.

Write $b=2m$ with $m$ odd. Vertices are residues $r$ modulo $m$. Give each vertex two edges labeled by parity. The even edge goes to $r/2$ with map $x/2$. The odd edge goes to $(r^2+1)/2$ with map $(cx+1)/2$, where $c$ is the unique odd digit congruent to $r$ modulo $m$. Division at vertices means multiplication by the inverse of two, or the unique operation for $m=1$. These transitions follow by reduction of the recurrence. Every slope has valuation $-1$ at two, so (I) holds. A parity block and its initial vertex fix the edge block.

Fix any $A>0$. Apply (II) with factor constant $mA$, the preceding $B$ and $\eta=1$. For every sufficiently large $n$ the length-$Kn$ word from $y$ has more than $mAn$ factors and at most $mP(n)$. Thus $P(n)>An$ for all such $n$. A repeated state gives eventual periodicity and bounded factor counts. This proves Theorem~\ref{thm:digits}. In base ten the cycle $\val{state0},\val{state1},\val{state2},\val{state3},\val{state4}$ gives the repeating parity block $\val{parity}$. The argument never requires the orbit to avoid any residue. In base two the map is ceiling division by two and every start reaches one.

For every even base the same divergence holds for the \emph{digit} word of a nonrepeating orbit. Use one vertex with one loop per digit carrying its prescribed affine map and apply (II). If $4\mid b$, odd $x$ gives $(x\bmod b)x+1\equiv2\pmod4$, so odd states stay odd. Parity then has form $0^j1^\infty$ and at most $n+1$ factors. Our argument decides neither the existence of a nonperiodic decimal orbit nor the fate of any given start.

\section{Verification and scope}
The Lean library proves all five compared statements: the criterion with its counterexamples, the forward implication, the counterexample construction, the parity theorem and its decimal specialization. The construction uses neither published theorem. The others use finiteness for $S$-unit equations over $\mathbb Q$ and Schlickewei's Subspace Theorem with rational coefficients, both proved in the package from Ralf Stephan's Lean library \href{https://github.com/rwst/Subspace-Theorems}{rwst/Subspace-Theorems} (commit \texttt{e345643}, Apache License 2.0). A program checks the decimal cycle and the printed digits of $\kappa$ exactly. AI systems developed the proof, formalization and manuscript.

\FloatBarrier

\section{Formal Verification, Reproducibility, and AI Disclosure}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Cycle\allowbreak{}Products\allowbreak{}Factor\allowbreak{}Complexity\allowbreak{}Affine\allowbreak{}Walks} ($2509$ public declarations axiom-checked in the sealed snapshot, plus $77$ generated lemmas; $2482$ declarations listed in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $5$ of $5$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $4$ of $4$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $5$ of $5$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 5/5 exact (automated check only). Witnesses (CycleProductsFactorComplexityAffineWalks/axioms.out): 5 of 5 binder-inhabitation checks checked by the kernel build.
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures (selected for this paper: $11$ definitions, $5$ theorem signatures), $5$ of $5$ binder-inhabitation checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/cycle-products-factor-complexity-affine-walks}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2027-\allowbreak{}01-\allowbreak{}01-\allowbreak{}000139}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{1}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:criterion}: Cycle criterion & Lean Kernel & \texttt{Cycle\allowbreak{}Products\allowbreak{}Factor\allowbreak{}Complexity\allowbreak{}Affine\allowbreak{}Walks.\allowbreak{}theorem\allowbreak{}A} \\
Proposition~\ref{prop:growth}: Growth & Lean Kernel & \texttt{Cycle\allowbreak{}Products\allowbreak{}Factor\allowbreak{}Complexity\allowbreak{}Affine\allowbreak{}Walks.\allowbreak{}theorem\allowbreak{}A\_\allowbreak{}a} \\
Proposition~\ref{prop:tour}: Integer counterexamples & Lean Kernel & \texttt{Cycle\allowbreak{}Products\allowbreak{}Factor\allowbreak{}Complexity\allowbreak{}Affine\allowbreak{}Walks.\allowbreak{}theorem\allowbreak{}A\_\allowbreak{}b} \\
Theorem~\ref{thm:digits}: Last digits & Lean Kernel & \texttt{Cycle\allowbreak{}Products\allowbreak{}Factor\allowbreak{}Complexity\allowbreak{}Affine\allowbreak{}Walks.\allowbreak{}theorem\allowbreak{}B} \\
Corollary~\ref{cor:decimal}: Decimal case & Lean Kernel & \texttt{Cycle\allowbreak{}Products\allowbreak{}Factor\allowbreak{}Complexity\allowbreak{}Affine\allowbreak{}Walks.\allowbreak{}theorem\allowbreak{}B\_\allowbreak{}decimal} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

AI systems generated and checked this work, including the proof architecture, formalization, computational checks, and drafting of this manuscript. No human mathematician has yet refereed the proof.

\end{document}